\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.03in,headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathpazo,tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\definecolor{ink}{HTML}{183955}
\definecolor{sea}{HTML}{00746E}
\definecolor{rust}{HTML}{A74220}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ext}{\operatorname{Ext}}
\newcommand{\ch}{\mathcal C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\hypersetup{pdftitle={Three-free embeddings of finite graphs},pdfauthor={Saijun Wang},
pdfsubject={Thompson's freeness index and K3 Problem 1.86},
pdfkeywords={spatial graphs, freeness index, depth-first search, handlebodies}}
\title{Three-free embeddings of finite graphs}
\author{Saijun Wang}
\date{December 20, 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries \@title\par}
    \vspace{7pt}
    {\large \@author\par}
    {\small \@date\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove that every finite graph can be embedded in $S^3$ so that
deleting any set of at most three edges leaves a graph whose complement
has free fundamental group. A single embedding works for all choices of
edges, including those whose removal disconnects the graph. This answers
the existence questions in Thompson's Problem 1.86 in the K3 list.
In fact, we can mark edges that connect the vertices of each component
without forming cycles and count only deletions of marked edges towards
the bound of three. We construct the embedding explicitly and compute
the resulting fundamental groups from diagrams on spheres.
\end{abstract}

\section{Introduction}
Fix a finite graph $G$. Can we embed $G$ in the three-sphere $S^3$
so that its complement has free fundamental group, and so that this
remains true after erasing any set of at most two edges? This is the embedding question in Thompson's Problem 1.86(b) of the K3 list
\cite[pp.~77--78]{K3}. We prove that the answer remains yes for three deletions.

All graphs are finite and undirected. We allow loops and multiple
edges and write $uv$ for an edge joining $u$ to $v$. By an \emph{embedding} we mean a piecewise linear
embedding $f:G\hookrightarrow S^3$. Write $E(G)$ for the edge set.
For $S\subseteq E(G)$, the graph $G-S$ is obtained by deleting the
interiors of the edges in $S$. We keep all vertices, including any
that become isolated. The embedding of $G-S$ is the restriction of $f$.

\begin{theorem}\label{thm}
Every finite graph $G$ admits an embedding $f:G\hookrightarrow S^3$
such that deleting any set of at most three edges leaves a graph
whose complement has free fundamental group. That is,
\[
  \pi_1\bigl(S^3\setminus f(G-S)\bigr)\ \text{is free for every }
  S\subseteq E(G)\ \text{with } |S|\le 3 .
\]
\end{theorem}

The choice $S=\varnothing$ includes the original graph. For example,
if $G$ has four edges, the same $f$ must work for the full graph, the
four ways to delete one edge, the six ways to delete two, and the
four ways to delete three. We never move a surviving edge.

Following Thompson \cite[Definitions 1--3]{Tho}, we call $f$ \emph{free}
if $\pi_1(S^3\setminus f(G))$ is a free group. This includes the trivial group. For an integer $k\ge0$,
we call $f$ \emph{$k$-free} if its restriction to $G-S$ is free for every
$S$ with $|S|\le k$. Thus Theorem~\ref{thm} says that every finite graph
has a $3$-free embedding.

\newpage
\subsection*{The freeness index and the K3 problem}
Thompson's \emph{freeness index} measures how large $k$ can be
for a $k$-free embedding \cite{Tho}. Problem 1.86 asks for $2$-free
embeddings of connected cubic graphs in (a) and of all graphs in (b).
Here cubic means that each vertex has degree three. Theorem~\ref{thm}
gives both. As for (c), no graph admits a $2$-free embedding but lacks
a $3$-free one. If we cap the index at the number of edges, it equals
two precisely for graphs with two edges (Section~\ref{sec:end}).

\subsection*{Related results}
Thompson \cite[Theorems 13 and 15]{Tho} constructed $1$-free embeddings
of connected graphs and $3$-free embeddings of Hamiltonian graphs,
those with a cycle through all vertices.
The first result also provides disjoint disks bounded by a prescribed
family of disjoint cycles, with disk interiors missing the graph.
The second gives such a disk for a prescribed cycle through all
vertices. We impose no such disk condition. Thompson also obtained
$2$-free embeddings from strong embeddings in closed orientable
surfaces, in which the closures of the faces are embedded disks
\cite[Section 8 and Theorem 27]{Tho}. Theorem~\ref{thm} requires no
surface hypothesis. It settles the bounds two and three in Thompson's
Question 32 \cite{Tho}. The bound four remains outside our result.

One may ask for a free complement group for \emph{every} subgraph.
It suffices to test all edge deletions. Omitting an isolated vertex
restores a point to the complement and leaves its group unchanged by
Seifert--van Kampen \cite{Sei,VK}, since a punctured ball is simply
connected. For a fixed embedding, freeness for all subgraphs is
equivalent to \emph{flatness}, also called panelledness. Each cycle
must bound a disk whose interior misses the graph \cite[(1.3)]{RST93}.

Robertson, Seymour and Thomas \cite[(1.2)]{RST93} showed that a graph
admits a flat embedding if and only if it admits a \emph{linkless}
embedding, one in which disjoint cycles have linking number zero.
Equivalently, none of the seven graphs of the Petersen family can be
obtained by vertex deletions, edge deletions and edge contractions
\cite{RST95}.

For instance, the complete graph $K_6$ has no flat embedding.
Every embedding contains disjoint triangles with odd linking number
by Sachs \cite{Sa83,Sa84} and Conway and Gordon \cite[Theorem 1]{CG}.
Nine deletions leave just these triangles. Thompson
\cite[Proposition 11]{Tho} gives indices $8$ for $K_6$ and $4$ for
the Petersen graph.

Ozawa and Tsutsumi \cite[Theorem 1.1]{OT} characterize embeddings
for which every \emph{connected} subgraph has free complement group.
These are the \emph{primitive} embeddings of Section~\ref{sec:end}.

\medskip\noindent\textbf{Plan of the proof.}\enspace
We mark certain edges in Section~\ref{sec:tree}. In the group
presentation of Section~\ref{sec:group}, deleting an unmarked edge
erases a generator and deleting a marked edge adds a relation.
A drawing on a sphere makes the generators occur in the same order
in all the relations. This order and the way the marked edges fit
together allow us to eliminate up to three relations.

\newpage
\section{Which edges count towards the bound?}\label{sec:tree}
A \emph{tree} is a connected graph with no cycles. A \emph{spanning tree} of a connected graph is a subgraph that is
a tree and contains all the vertices.
For any graph $G$, a \emph{spanning forest} $T$ is the union of one
spanning tree from each component. An isolated
vertex contributes a one-vertex tree. We mark the edges of $T$, calling them \emph{tree edges}. We call the remaining edges \emph{chords}.

Choosing one \emph{root} vertex in each tree gives a \emph{rooted spanning forest}. We say that $u$
is an \emph{ancestor} of $v$, and $v$ a \emph{descendant} of $u$, if
$u$ lies on the unique path in $T$ from the root to $v$. This includes
$u=v$. We want each chord to have its two endpoints on a common tree path
starting at the root. For example, in a triangle rooted at $r$, choosing
both edges incident to $r$ fails this condition. The remaining edge
joins two different branches.

\paragraph{How to choose the forest.}
In each component, choose a root and mark it as visited.
Whenever the current vertex has an unvisited neighbor, follow an edge
to that neighbor, record the edge and mark the new vertex. If no such neighbor exists, retrace the edge by which the current
vertex was first reached, or stop if at the root. This procedure
is called \emph{depth-first search}.

Each recorded edge adds one new vertex, so these edges form a tree with the root. The search visits the whole component, since it
cannot finish with an edge from a visited vertex to an unvisited one.
Moreover, if $u$ is visited before a neighbor $v$, then $v$ must be
visited before the search finishes at $u$. Until then every new vertex
is a descendant of $u$. This proves the required property
\cite[Theorem 1]{Tar}. The argument works for parallel edges, and the
two ends of a loop coincide.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \dx in {0,6.5}{
\begin{scope}[xshift=\dx cm]
\coordinate (r) at (0,0);\coordinate (u) at (1.58,0);
\coordinate (v) at (3.16,0);\coordinate (w) at (4.74,0);
\coordinate (z) at (1.58,-1.09);
\draw[ink,line width=1.15pt] (r)--(u)--(v)--(w) (u)--(z);
\ifdim\dx pt=0pt
\draw[rust,densely dashed,line width=.85pt]
 (r) .. controls (.68,1.85) and (4.00,1.85) .. node[above,pos=.5]{$c$} (w)
 (r) .. controls (.81,.86) and (2.30,.86) .. node[above,pos=.48]{$a$} (v)
 (u) .. controls (2.52,-.99) and (3.98,-.99) .. node[below,pos=.48]{$d$} (w)
 (r) .. controls (0,-.85) and (.82,-1.09) .. node[below left=1pt,pos=.52]{$b$} (z);
\else
\foreach \x/\y/\k in {0.79/.27/1,2.37/.27/2,3.95/.27/3,1.92/-.58/4}
\node[sea] at (\x,\y) {\scriptsize\bfseries \k};
\node[ink] at (2.37,1.05) {Recorded edges in order};
\fi
\foreach \p/\side in {r/left,u/above,v/above,w/right,z/below}
\fill[ink] (\p) circle(2.15pt) node[\side=2pt] {$\p$};
\end{scope}}
\draw[ink!32] (5.62,-1.31)--(5.62,1.22);
\end{tikzpicture}\par
\parbox{.96\linewidth}{\small\textbf{Figure 1.} Start at $r$ and follow
$r,u,v,w$. Backtrack through $v$ to $u$, then visit $z$. The solid edges
form the spanning tree on the right. The dashed edges $a=rv$, $c=rw$,
$d=uw$ and $b=rz$ are the chords.}
\end{center}

\begin{theorem}\label{strong}
Let $T$ be a rooted spanning forest of $G$ in which every chord joins
an ancestor to a descendant. There is an embedding of $G$ in $S^3$ for
which the complement of the remaining graph has free fundamental group
after deleting any number of chords and at most three tree edges.
\end{theorem}

For instance, in Figure~1 we may delete $ru,uv,vw$ and also $b$.
This is a deletion of four edges. Only the first three count.
Since the search always supplies a suitable forest, Theorem~\ref{strong}
implies Theorem~\ref{thm} by taking any set of at most three edges.

\newpage
\section{A diagram on a sphere}
We first work with one nonempty connected graph. Fix a tree $T$ as
in Theorem~\ref{strong}, with root $r$. We use a sphere to record the
edges. Each tree edge will be represented by a circle, and each chord
by an arc. An arc will meet a circle exactly when the tree path joining
the ends of the chord uses that tree edge. We also need the arcs to
meet the circles in a consistent order.

\paragraph{The order of the chords.}
For a vertex $v$, let $T_v$ be the subtree consisting of $v$ and its
descendants. If $v\ne r$, let $p(v)$ be its parent, the preceding
vertex on the path from $r$ to $v$. Write $e_v=p(v)v$. A vertex with
parent $v$ is a child of $v$. For a chord $c$, write $a(c)$ for the
ancestor endpoint and $d(c)$ for the descendant endpoint. They agree
for a loop.
\par
Assign each vertex $v$ a nondegenerate closed interval $I_v$
of the real line. Starting at the root, place disjoint intervals for the children in the interior of the parent interval,
leaving gaps. For each $c$ with $d(c)=v$ choose a distinct $x_c$ in
$\operatorname{int} I_v$ outside all child intervals. The coordinates $x_c$ are
distinct and
\[
 x_c\in I_v\quad\Longleftrightarrow\quad d(c)\in T_v .
\]
Order the chords once and for all by increasing $x_c$. The chords ending
in any one subtree form a consecutive block in this order.

\paragraph{Rectangles and boundary arcs.}
Regard a sphere $\Sigma$ as $\R^2\cup\{\infty\}$. Choose positive numbers
$h_v$ and $b_v$ strictly decreasing down each branch. For $v\ne r$, choose $h_v<t_v<h_{p(v)}$, and put
\[
 R_v=I_v\times[-b_v,t_v],\qquad m_v=\partial R_v .
\]
For each chord draw the vertical segment
$L_c=\{x_c\}\times[0,h_{a(c)}]$ on $\Sigma$. The segments are pairwise
disjoint. No $x_c$ is an endpoint of any $I_v$. Two rectangles are either disjoint or strictly nested. Each $L_c$ can meet $m_v$ only on the top edge of $R_v$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.84cm,every node/.style={font=\small}]
\foreach \leftx/\rightx/\boty/\topy/\lab in {0/11.65/1.10/3.38/u,.5/7.90/.78/2.22/v,2.62/7.42/.40/1.11/w,8.45/11.14/.64/1.86/z}{
  \draw[sea,line width=.9pt,fill=sea,fill opacity=.045] (\leftx,-\boty) rectangle (\rightx,\topy);
  \node[sea,anchor=south west,inner sep=2pt] at (\leftx,\topy) {$m_{\lab}$};}
\foreach \x/\nam/\high in {1.68/a/4.02,3.95/c/4.02,6.26/d/2.74,9.88/b/4.02}{
  \draw[rust,line width=1.1pt] (\x,0)--(\x,\high);
  \fill[rust] (\x,0) circle(1.85pt);
  \fill[rust] (\x,\high) circle(1.85pt) node[above=1pt] {$L_{\nam}$};}
\end{tikzpicture}\par\medskip
\parbox{.96\linewidth}{\small\textbf{Figure 2.}
The same graph as in Figure~1. The two children $v,z$ of $u$ give
disjoint rectangles inside $R_u$. The chord $d=uw$ has tree path
$u,v,w$, so $L_d$ meets $m_v$ and $m_w$ and misses $m_u$ and $m_z$.
Along the top of $m_u$, from left to right, one reads $a,c,b$.}
\end{center}
\newpage
\section{Building the embedding}\label{sec:build}
Thicken the tree to a ball. Each chord will run from a vertex to
the boundary of this ball, pass through a second ball, and return
to its other endpoint. The marked sphere separates the two balls.

\paragraph{Neighborhoods and exteriors.}
For a graph $H\subset S^3$ with closed regular neighborhood $N(H)$,
its \emph{exterior} $\ext(H)=S^3\setminus\operatorname{int}N(H)$ has the
homotopy type of $S^3\setminus H$. We build $N(H)$ from one ball per
vertex and one tube per edge \cite[pp.~31--49]{RS}. A tube is a copy of
$D^2\times[0,1]$. Its end disks, called its feet, are attached to
the vertex balls. The middle circle $\partial D^2\times\{1/2\}$
is the \emph{meridian} of the edge.

\paragraph{The tree ball.}
Attach just the tree tubes to the vertex balls, using disjoint feet. This gives a ball $B_T$, as is seen by
adding one leaf at a time. Cut its boundary along the meridians of the tree edges. Each vertex gives a planar piece consisting
of the exposed vertex sphere with half-tube collars attached.

Identify $\partial B_T$ with $\Sigma$ so that the meridian of $e_v$
maps to $m_v$. Indeed, put $R_r=\Sigma$ and let $P_v$ be $R_v$ minus the
interiors of its child rectangles. The pieces $P_v$ have exactly the
required boundary incidences. A tree edge $e_v$ gives the common
boundary circle of $P_v$ and $P_{p(v)}$. For completeness, choose the maps on the circles to respect the
boundary orientations induced by corresponding pieces. They extend
over the pieces since each is a sphere with the same number of open
disks removed as its counterpart. One can cut each pair of pieces along
matching systems of arcs joining their boundary components into disks
and then extend across the disks. For a single vertex simply identify
the two spheres.

The lower tip of $L_c$ lies in the interior of $P_{d(c)}$ by the interval
construction. Its upper tip lies in the interior of $P_{a(c)}$, above
the tops of all child rectangles there and below the top of its own
rectangle when $a(c)\ne r$. Choose distinct attachment points for these
tips on the exposed vertex spheres, away from the tree tubes. We can
match them to the prescribed tips by adjusting the identification inside
each planar piece relative to its boundary. Indeed, one can move interior
points along arcs avoiding the other marked points, using temporary
positions if necessary.

\paragraph{Adding the chords.}
Glue a second ball $B$ to $B_T$ along $\Sigma$, giving $S^3$. In disjoint
small disk neighborhoods of the segments $L_c$, push their interiors
slightly into a collar in $B$. The resulting properly embedded arcs $\alpha_c$ cobound
pairwise disjoint disks $\Delta_c$ with $L_c$. Attach thin chord tubes
along the $\alpha_c$, with feet small enough to miss every tree tube.

Join the centers of all tube feet radially to their vertex centers and
use the tube cores between feet. This defines $f:G\hookrightarrow S^3$. For \emph{any} subset of edges, all the vertex balls together with the
tubes of just those edges form a regular neighborhood of the corresponding
spanning subgraph. This follows from the radial model in each ball,
including the case of an isolated vertex.

\newpage
\section{The group after deleting edges}\label{sec:group}
Keep all the tree edges at first. Each retained chord gives a free
generator. Now delete tree edges. Each deletion imposes one relation
on these generators. The diagram determines the relations.

\paragraph{The words.}
Write $\ch=E(G)\setminus E(T)$ for the set of chords. Fix a set
$J\subseteq\ch$ of chords to keep. Give each $c\in J$ a symbol $X_c$.
For every nonroot vertex $v$, form a word $W_v(J)$ by scanning the
chords in $J$ from left to right in the order of their $x_c$.
Write down $X_c$ exactly when the tree path from $a(c)$ to $d(c)$
uses $e_v$. In particular, the generator of a loop occurs in no word.
An empty word stands for the identity.

\begin{prop}\label{pres}
Fix the embedding $f$ of Section~\ref{sec:build}. Keep the chords
in $J$ and delete the other chords. Delete also the tree edges in
$F\subseteq E(T)$. Then, for $S=(\ch\setminus J)\cup F$,
\begin{equation}\label{eq:pres}
 \pi_1\ext(f(G-S))\cong
 \big\langle X_c\ (c\in J)\ \big|\ W_v(J)=1\ (e_v\in F)\big\rangle .
\end{equation}
This presentation holds for all $J$ and $F$ simultaneously.
\end{prop}
\begin{proof}
\emph{Step 1. A free basis for the chords.}
Retain the chord tubes in $J$ and all tree tubes. Call the resulting exterior $M_J$. It is $B$
drilled along the $\alpha_c$ for $c\in J$. Truncating the disks $\Delta_c$ for $c\in J$
at the tubes gives properly embedded disks that cut $M_J$ into a ball.
Indeed, cutting along a truncated disk opens the corresponding
boundary-parallel tunnel back to the boundary within its collar.
These operations have disjoint supports and leave a ball.

The group $\pi_1(M_J)$ is free on generators $X_c$, one for each disk.
A transverse loop reads a word by its signed crossings with the disks.
To see this, keep a product neighborhood of each disk, collapse the
remaining ball to a point, and collapse each disk factor in its product.
The ball is a contractible subcomplex after subdivision, so collapsing
it is a homotopy equivalence. The disk factors can then
be contracted to their centers. The resulting wedge of circles has one loop per
disk and gives the stated basis \cite[Proposition 0.17 and Example 1.21]{Hat}. For an unbased loop the word is determined up to
conjugacy.

\emph{Step 2. Reading the tree meridians.}
Along $\Sigma$, each truncated disk follows $L_c$ away from small
neighborhoods of its tips. Push $m_v$ slightly into $M_J$ when reading its word. Take the push small enough to preserve the transverse intersections with the disk traces. The original circle misses the tips and can
meet $L_c$ only on its top side. The bottom side has negative height
and the vertical sides miss every $x_c$. Consequently
\[
 m_v\cap L_c\ne\varnothing
 \quad\Longleftrightarrow\quad
 x_c\in I_v\text{ and } h_{a(c)}>t_v
 \quad\Longleftrightarrow\quad e_v\text{ lies on the tree path of }c .
\]
For the second equivalence, $x_c\in I_v$ means $d(c)\in T_v$.
Then $a(c)$ is either in $T_v$, of height at most $h_v$, or a strict
ancestor of $v$, of height at least $h_{p(v)}$.

Start $m_v$ at its upper left corner and traverse the top to the right.
Coorient each truncated disk toward increasing $x$ along its vertical
trace. This single choice works on every circle. All crossings are
positive, each occurs once, and the word read is exactly $W_v(J)$.

\newpage
\emph{Step 3. The effect of deleting a tree edge.}
Deleting $e_v$ adds its tube to the exterior along the lateral annulus
$\partial D^2\times[0,1]$. This is a $2$-handle attached along $m_v$,
also when deletion disconnects the graph. The attaching annuli are
pairwise disjoint. Apply Seifert--van Kampen \cite[Theorem 1.20]{Hat} one tube at a time,
thickening the gluing annulus by collars. This gives the quotient of $\pi_1(M_J)$
by the normal closure of the $W_v(J)$ for $e_v\in F$. Explicitly, each attaching annulus has cyclic fundamental group
generated by $m_v$, whereas the tube is simply connected.
Paths from a common basepoint only conjugate the relators. This proves
\eqref{eq:pres}.
\end{proof}

\subsection*{A calculation for the graph in Figure 1}
We now compute two groups for the same embedding. First keep all
four chords. We use the chord names $a,c,d,b$ for the generators in
this order. For instance, removing $uv$ from the tree separates $\{v,w\}$
from $\{r,u,z\}$. Exactly $a,c,d$ have endpoints on opposite sides.
Their arcs therefore cross $m_v$, and the top edge of the rectangle
gives the word $acd$. Figure~2 gives the entire list.
\[
\renewcommand{\arraystretch}{1.23}
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{Tree edge} & \text{Meridian} & \text{Word with all chords}
 & \text{Word after deleting }b\\
\hline
 ru & m_u & acb & ac\\
 uv & m_v & acd & acd\\
 vw & m_w & cd  & cd\\
 uz & m_z & b   & 1
\end{array}
\]
\emph{Delete three tree edges.}
Delete $ru,uv,vw$ and keep $uz$. We impose the first three words as
relations. The fourth is unused because its tree edge remains. The
presentation is
\[
  \langle a,c,d,b\mid acb=1,\ acd=1,\ cd=1\rangle .
\]
From $cd=1$ we get $d=c^{-1}$. Substituting in $acd=1$ gives $a=1$,
so $acb=1$ gives $b=c^{-1}$. This leaves one generator $c$ with
no relation. The complement group is infinite cyclic.

\medskip\noindent
\emph{Delete the same tree edges and also the chord $b$.}
Now use the last column of the table. Deleting a chord removes
its generator and erases that letter from every word. We obtain
\[
  \langle a,c,d\mid ac=1,\ acd=1,\ cd=1\rangle .
\]
Again $d=c^{-1}$ and $a=1$. This time $ac=1$ forces $c=1$ as well.
The group is trivial, hence free of rank zero. This is the four-edge
deletion mentioned after Theorem~\ref{strong}.

\paragraph{What persists in general.}
The number of deleted tree edges bounds the number of relations.
Every word is obtained from the same list of distinct letters by
erasing some of them without changing the order of those that remain.
We next use the positions of the tree edges to control which letters
can occur together.

\newpage
\section{Eliminating up to three tree relations}
\setlength{\parskip}{2pt}
\begin{lemma}\label{elim}
If we delete at most three tree edges, the group in \eqref{eq:pres} is free for every choice of retained chords.
\end{lemma}
\begin{proof}
Each relation word is a subsequence of one list of distinct
generators. Discard empty words. If $X$ occurs in just one word $UXV$,
solve $UXV=1$ for $X=U^{-1}V^{-1}$. We may drop this generator
and relation because no other relation involves $X$. Repeat as long
as possible. If two nonempty words remain, they use the same letters
in the same order, so one is redundant and the other eliminates a
generator. A single nonempty word also eliminates a generator.

It remains to treat three nonempty words. Number the deleted tree
edges $1,2,3$ and classify letters by the words in which they occur.
For instance, type $12$ means that the letter occurs in words $1$ and
$2$ only. Unused
generators are free. Every letter in use occurs in at least two words.

Say one tree edge is \emph{above} another if the path from the root
to the latter passes through the former. Edges sharing a letter lie
on one chord's tree path and hence one lies above the other. If two
edges are on separate branches, each must therefore share a letter
with the third. The third must lie above both, since the edges above
a given edge lie on a single path. This leaves two cases.

\medskip\noindent\textbf{Fork.}\enspace
Edges $2,3$ lie on separate branches below edge $1$. The only possible letter types are $12$ and $13$.
Chords of each type end in the corresponding lower subtree.
The two intervals are disjoint, so the first word is
the concatenation of the other two in one order or the other. Drop the
first relation and eliminate a letter from each of the disjoint words.

\medskip\noindent\textbf{Chain.}\enspace
Number the edges $1,2,3$ along a path away from the root. Only the types
$12$, $23$ and $123$ can occur among letters in use. In particular, $13$
is impossible since the path would traverse edge $2$ as well.
Chords of types $23$ and $123$ end in the deepest subtree.
A chord of type $12$ cannot end there, since it would also cross edge
$3$. Thus, ignoring unused letters, types $23$ and $123$ together
form a block $D$. Let $A,B$ be the type-$12$ words to the left
and right of the block, and let $C$ be the subsequence of $D$ consisting of its type-$123$ letters, which need not be consecutive.
The three words in order are
\[
             ACB,\qquad ADB,\qquad D .
\]
With $D=1$, the middle relation becomes $AB=1$, so $B=A^{-1}$.
The first now reads $ACA^{-1}=1$, equivalent to $C=1$. Thus the three
relations reduce to $AB=1$, $C=1$ and $D=1$.
If $D$ has a letter outside $C$, it occurs just once in $D$ and nowhere in $AB$ or $C$. Eliminate it using $D$.
Otherwise $D=C$ and one relation is redundant. The words $AB$ and $C$
use disjoint alphabets, so each nonempty one eliminates a letter.
No relation remains.
\end{proof}

\noindent\emph{Proof of Theorems~\ref{thm} and~\ref{strong}.}
For nonempty connected $G$, take $J=\ch\setminus S$ and $F=S\cap E(T)$ in
Proposition~\ref{pres} and apply Lemma~\ref{elim}.
The empty graph has complement $S^3$. For disconnected $G$, embed its components in disjoint balls. After any allowed deletion,
Seifert--van Kampen \cite[Theorem 1.20]{Hat} gives the free product of the
component exterior groups, since the separating spheres and the
region outside the balls are simply connected.
This proves Theorem~\ref{strong}, hence Theorem~\ref{thm} by Section~\ref{sec:tree}.\hfill$\square$

\newpage
\setlength{\parskip}{3pt}
\section{Consequences and a limitation}\label{sec:end}
\paragraph{The numerical index.}
Thompson defines the index by maximizing $k$ and assigns an
$m$-edge graph with a panelled embedding the value $m$
\cite[Definition 3 and Section 4]{Tho}. For $m=|E(G)|$ we distinguish the two conventions by writing
\[
 d(G)=\sup\{k\in\mathbb Z_{\ge 0}:G\text{ admits a }k\text{-free embedding}\},
 \qquad d_m(G)=\min\{m,d(G)\}.
\]
If all deletions work for one embedding, $d(G)=+\infty$.
Theorem~\ref{thm} gives $d(G)\ge3$ and $d_m(G)\ge\min\{3,m\}$.
Consequently $d_m(G)=2$ exactly when $m=2$, for instance for a path
of length two. With the cap, the numerical bound in part (b) requires
$m\ge2$. The existence of a $3$-free embedding has no size exception.

\medskip\noindent\textbf{Deletions preserving connectivity.}\enspace
A \emph{handlebody} is a ball with finitely many $1$-handles attached.
A collection of disjoint loops on its boundary is
\emph{primitive} if it admits disjoint properly embedded disks whose
boundaries meet the corresponding loops once and miss the others.

\begin{corollary}\label{primitive}
Suppose $G$ is connected. For the embedding in Section~\ref{sec:build},
if $|S\cap E(T)|\le3$ and $G-S$ is connected, the edge meridians
indexed by $S$ form a primitive set on $\partial\ext(f(G))$.
\end{corollary}
\begin{proof}
For every $S'\subseteq S$, the graph $G-S'$ contains the connected
spanning subgraph $G-S$. Its exterior has free fundamental group by
Proposition~\ref{pres} and Lemma~\ref{elim}. It is also irreducible.
Indeed, a sphere in the interior bounds a ball on the side disjoint from
the connected graph neighborhood by Alexander's theorem \cite{Alex}.
The exterior is therefore a handlebody by the free-group criterion
\cite[Theorem 5.2]{Hem}. Alternatively, the exterior is a connected sum of handlebodies by \cite[Definition 1]{Tho}, and its boundary is connected.

Deleting each edge returns its tube as a $2$-handle, whether or not
it is a tree edge. Thus attaching $2$-handles along \emph{any subset}
of these meridians gives a handlebody. Gordon's theorem \cite{Gor}
now gives the assertion.
\end{proof}
In particular, put $S=E(G)\setminus E(T')$ for a spanning tree $T'$.
The conclusion holds whenever $|E(T)\setminus E(T')|\le3$.
The disks may depend on $T'$. For comparison, the criterion for a
primitive embedding in Ozawa and Tsutsumi \cite[Remark 2.2]{OT}
requires the conclusion for \emph{every} spanning tree.

\medskip\noindent\textbf{Four tree edges.}\enspace
Take the path $0,1,2,3,4$ rooted at $0$, with leaves $5,6$ attached
at $3$. Add chords $a=02$, $b=15$, $f=04$, $c=24$, $d=16$ in that
$x$-order. Prioritize tree children in the search, taking $5,4,6$ in
that order at $3$. Place their intervals in this order, with $x_a$
to the left of $I_3$ in $I_2$ and $x_f<x_c$ in $I_4$.

Deleting the four path edges gives by \eqref{eq:pres} the presentation
\[
 \langle a,b,f,c,d\mid af,\ abfd,\ bfcd,\ fc\rangle .
\]
The outer relations give $a=c=f^{-1}$, and the third gives $d=b^{-1}$.
The second becomes $f^{-1}bfb^{-1}=1$, giving the nonfree group $\Z^2$.
This rules out $4$-freeness only for this embedding.

\newpage
\paragraph{Use of artificial intelligence.}
The author selected the problem and requested a solution and a critical
review. OpenAI's ChatGPT and Codex generated the construction, proofs,
examples, figures and manuscript, and assisted with literature searches and
checks of the arguments. The proof does not rely on computational
enumeration and has not been formally verified.
\end{document}